\pdftrailerid{}
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hmargin=1.08in,vmargin=0.96in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Reading a Slater sector from one noisy occupation snapshot},pdfauthor={Mark Gladden - Astra 6.2}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\TV}{TV}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\cC}{\mathcal C}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\sg}{\sigma}
\newcommand{\dif}{\mathbin{\triangle}}
\title{Reading a Slater sector from one noisy occupation snapshot}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct two complementary half-filled Slater states whose sector can be read from a single noisy occupation snapshot in a fixed basis, although every sufficiently small coordinate marginal has superpolynomially small distinguishing advantage. The off-diagonal support of the two one-particle projectors is a connected hypercube with a slice-wise folding matching, odd girth \(g\), degree \(cg\), and \(N=2^{cg-1}\) modes. A trace matched to the folded slices adds their shortest-cycle signals with the correct signs. Determinantal concentration controls the trace without assuming independence between slices. For independent symmetric bit flips at any fixed rate below one half, a suitable fixed degree-to-girth ratio gives vanishing one-snapshot error, even with equal edge magnitudes. Every preselected set of \(O(g^\alpha)\) coordinates and every adaptive transcript of depth \(O(g^\beta)\) have sector total variation smaller than every inverse power of \(N\), for fixed \(0<\alpha<2\) and \(0<\beta<3/2\). The unlifted folded cube admits a polynomial-shot decoder at fixed error rates below one half. Its pure one-snapshot limit remains open. Ring extremizers, a spectator identity, and exact finite examples delineate what one isolated loop can explain.
\end{abstract}

\section{What one occupation measurement can reveal}

Measure the occupations of sixteen fermionic modes, in a fixed basis, in one of two half-filled Slater states. It is possible that every group of four modes has exactly the same law in the two states and yet that the full distributions differ in total variation by \(3\sqrt5/25\). The first differing moments live on pentagons. No single pentagon carries much information, but the same sixteen modes support 192 of them. We give the signed matrix for this example below and the integer certificate for the distance in Section~\ref{sec:cert}. The example suggests a question about measurement, not reconstruction. If only two known states are possible, can \emph{one} occupation snapshot distinguish them reliably even after some bits have been read incorrectly?

A ring already shows why signs are hard to see locally. Changing the flux through the ring does not change the distribution on any proper subset. In a determinantal process the full-ring effect can itself be exponentially small. Our construction begins with a signed folded cube that admits many long loops of the same length. It then couples copies of the cube along additional directions. Their signs alternate, so a naive average of slice observables has zero mean in both sectors. The useful statistic corrects the phase on each slice before averaging. Its mean is small, but one bit scarcely affects it. Together those properties give one-shot discrimination.

The separation compares a sign test on the whole measured string with a reader who opens only a few of its coordinates. The sign test aggregates overlapping cycle signals without requiring independence of the coupled slices. This is a separation under the stated coordinate budgets, not a claim that all coordinates or correlations between slices are necessary for successful decoding.

\clearpage
All logarithms without a base are natural. We first state the separation in the connected family.

\begin{theorem}[One full snapshot versus coordinate access]\label{th:main}
Fix \(0<q\le1\), \(0<a<1\) and an integer \(c\ge2\) such that
\[
R=\frac{2^c q^2a^2}{e^2}>1.
\]
For every \(g=4m+1\), \(m\ge1\), there is an explicit pair of complementary rank-\(N/2\) real projections on \(N=2^{cg-1}\) modes. Their common off-diagonal support is connected with degree \(cg\) and odd girth \(g\). Let \(P_+\) and \(P_-\) be their occupation laws after independent symmetric bit flips of probability \((1-q)/2\).
\begin{enumerate}
\item A polynomial-time statistic of one complete snapshot has error at most
\begin{equation}
\exp\!\left(-\frac{N\mu^2}{32g^2}\right),\qquad
 \mu=\frac{2g!}{g^g}(qa)^g ,
 \label{eq:err}
\end{equation}
in either sector. At \(q=1\) the denominator improves to \(16g^2\). In particular \(\TV(P_+,P_-)\to1\) as \(m\to\infty\).
\item For any fixed \(0<\varepsilon<1\), the marginal TV on any set of \(O(g^{2-\varepsilon})\) coordinates is \(N^{-\omega(1)}\), uniformly in the set. For any fixed \(0<\varepsilon<1/2\), a randomized decision tree reading \(O(g^{3/2-\varepsilon})\) coordinates of one snapshot has transcript TV \(N^{-\omega(1)}\), uniformly in the tree. The constants in the budgets are fixed. Fewer than \(g\) coordinates give exact equality, even for an adaptive tree.
\end{enumerate}
\end{theorem}

The two ranges in part 2 are different. In the first, one may select the set using earlier independent preparations but not the current answers. In the second, one may choose the next coordinate in response to every answer so far. In either range, polynomially many preparations do not suffice for constant advantage. In contrast, the global statistic is a polynomial of degree \(g\) in the measured spins. Thus a restriction on the \emph{number of coordinates read} cannot be replaced by a degree restriction on functions of a full snapshot.

Urschel et al.\ give the cycle-sign determinant expansion and use opposite cycle signs to bound the difficulty of learning a determinantal kernel \cite[Eq.~(1), Lemma~2 and Theorem~2]{urschel}. Our problem is discrimination between two known laws. The signing construction is antecedent in Alon and Zheng \cite[Theorem~1.2, Lemma~3.2 and Proposition~1.3]{alon}: their anticommuting edge signings cover the full lifted support, including the folding generator. The equal-edge lift is also the normalized signed Cartesian product of Hong, Lai and Liu \cite[Corollary~4.2]{hong}. Our concentration input is the homogeneous determinantal inequality of Pemantle and Peres \cite{pemantle}. The question here is the combined fixed-basis noisy-readout and coordinate-access separation \emph{for the same pair} of Gaussian states, not the signing or product construction itself. Distances between Slater states and their determinantal laws have been studied in \cite{distance}. Orthogonality of the states alone is not a lower bound on the distance between measurements in this basis. The model excludes basis changes used in fermionic tomography \cite{grewal}.

Section~\ref{sec:algebra} builds the states. Section~\ref{sec:global} proves the noisy decoder and its resource bounds. Section~\ref{sec:local} proves the two coordinate obstructions. Sections~\ref{sec:base} and~\ref{sec:ring} contrast the unlifted and isolated-loop laws with the lift. Section~\ref{sec:cert} gives finite certificates and separates them from statistical estimates.

\section{Occupation laws and the signed geometry}\label{sec:algebra}

For a number-conserving Gaussian state with one-particle covariance \(0\le K\le I\), the occupied set \(X\subseteq [N]\) is determinantal:
\(\Prob(A\subseteq X)=\det K_A\), with subscripts denoting principal restrictions. Write \(C=2K-I\), \(s_i=2{\bf1}_{i\in X}-1\), \(D_s=\diag(s)\), and \(\chi_A(s)=\prod_{i\in A}s_i\). Expanding the product of the occupations on \(A\) by multilinearity gives
\[
\E_K\chi_A(s)=\sum_{B\subseteq A}(-1)^{|A|-|B|}2^{|B|}\det K_B=\det C_A .
\]
Fourier inversion on the sign cube, or the principal-minor expansion of the last determinant below, gives
\begin{equation}
 p_C(s)=2^{-N}\sum_{A\subseteq[N]}\chi_A(s)\det C_A
       =2^{-N}\det(I+D_s C). \label{eq:law}
\end{equation}
We write \(P_K\) for the occupation law with correlation kernel \(K\), and \(p_C\) for its spin probabilities with \(C=2K-I\). The formulas hold for singular correlations, including pure Slater projectors. For a rank-\(b\) projector the law is supported on \(b\)-subsets, with probability \(\det K_S\) there. For example, the generating function of \(|X|\) is \(\det(I+(z-1)K)=z^b\), and on that level inclusion and exact occupancy coincide.

Throughout, the sectors have spin kernels \(+C\) and \(-C\). They have identical even moments. Independent symmetric bit errors multiply a degree-\(j\) moment by \(q^j\), where \(q=1-2\eta\). Hence the observed law is exactly the one with kernel \((I\pm qC)/2\), a special case of Bernoulli noise for DPPs \cite[Theorem~2.1]{borodin}. With \(C^2=I\), the same correlation is obtained grand canonically from the one-body Hamiltonian \(\mp C\) at inverse temperature \(\beta\) by setting \(q=\tanh(\beta/2)\). This equivalence concerns the measured distributions, not a canonical, fixed-number thermal state.

\subsection{The base involution}

Put \(h=g-1\), \(n=2^h\). On bitstrings \(x\in\{0,1\}^h\) define signed flips
\[
 \Gamma_j|x\rangle=(-1)^{\sum_{i<j}x_i}|x\oplus e_j\rangle,\quad
 0\le j<h,\qquad
 \Gamma_*=\Gamma_0\Gamma_1\cdots\Gamma_{h-1}.
\]
The sign does not depend on the bit being flipped, so each \(\Gamma_j\) is a real symmetric involution. For \(i<j\), flipping \(i\) changes the \(j\) sign and flipping \(j\) leaves the \(i\) sign alone. Thus distinct flips anticommute. Reversing \(h\) factors costs \((-1)^{h(h-1)/2}=1\) because \(4\mid h\). It follows that \(\Gamma_*\) is symmetric, squares to \(I\), and anticommutes with each flip since \(h-1\) is odd. Its support translates each \(x\) by the all-ones vector. Consequently
\[
 W_g=\sum_{j=0}^{h-1}\Gamma_j+\Gamma_*,\qquad C_g=W_g/\sqrt g,\qquad
 W_g^2=gI .
\]
No generator fixes a vertex and their supports are disjoint. Thus the diagonal is zero and every nonzero entry of \(W_g\) is a sign.

The binary support generators have a single nontrivial dependence involving all \(g\) generators. A closed odd walk must use each an odd number of times and hence has length at least \(g\). At length \(g\) each occurs once. No proper segment closes, so every ordering of the generators at any start gives a simple cycle. Modulo the \(2g\) choices of orientation and start, there are
\begin{equation}
 M_g=\frac{n(g-1)!}{2} \label{eq:count}
\end{equation}
shortest odd cycles. Any chord would split one into two cycles, one odd and shorter. Each such vertex set therefore supports just one unoriented cycle.

\subsection{Adding coupled slices}

For \(k\ge1\), let \(H_k\) be the sum of the first \(k\) ordinary signed flips, now on \(k\) bits, and let \(P=\diag(p_y)\), \(p_y=(-1)^{|y|}\). We have \(H_k^2=kI\) and \(PH_k=-H_kP\) since every flip changes parity. On the \(N=2^kn\) modes indexed by \((y,x)\) set
\begin{equation}
 Q=P\otimes C_g,\qquad J=(H_k/\sqrt{k})\otimes I_n,\qquad
 \widetilde C=aQ+\sqrt{1-a^2}\,J .\label{eq:lift}
\end{equation}
Both summands before weighting are symmetric, traceless involutions, and \(QJ=-JQ\). Hence \(\widetilde C^2=I\) and \(\Tr\widetilde C=0\), so \((I\pm\widetilde C)/2\) are complementary half-filled pure Slater projectors.

The support is the Cartesian product of the base graph with a \(k\)-cube. Equivalently, it is a cube on \(h+k\) bits plus the matching that flips all \(h\) base bits. It is connected and has degree \(g+k\). The auxiliary generators are independent of the base generators. The parity argument for closed walks still applies and every shortest odd cycle lies in one slice. The magnitudes of its edges are \(a/\sqrt g\), and those between slices are \(\sqrt{1-a^2}/\sqrt k\). For \(k=(c-1)g\), these scales have constant ratio. Neither stays constant in absolute size as \(g\) increases. They are equal when \(a^2=1/c\).

Figure~\ref{fig:slice} shows why the sign attached to a slice matters. The unsigned graph looks the same in the two rows, but an odd cycle has opposite sign products in adjacent slices.

\begin{figure}[htbp]
\centering\includegraphics[width=0.92\linewidth]{figs/slice.pdf}
\caption{A ten-vertex restriction of the lift at \(g=5, k=1\), with decimal base labels \(\sum_{j=0}^3 2^j x_j\). Each row follows the same pentagon; the curved edge belongs to the folding matching. The positive vertical edges join equal base coordinates. The product of the five slice-edge signs is positive above and negative below. Weighting each slice trace by \(p_y\) compensates this reversal. The other base vertices and their edges are omitted.}\label{fig:slice}
\end{figure}

\section{A matched trace and its concentration}\label{sec:global}

For a real contraction \(B\), measured in the same coordinates as the spins, define
\[
 F_B(s)=N^{-1}\Tr[(D_s B)^g].
\]
The matrix in the statistic need not be the spin kernel. This freedom lets us normalize the observed slice contribution without attenuating it a second time.

\begin{lemma}[Shortest-cycle mean]\label{lem:mean}
Let \(C,B\) be real symmetric zero-diagonal contractions with \(\operatorname{supp} B\subseteq\operatorname{supp} C\). Suppose the latter graph has odd girth \(g\). For \(0\le q\le1\), under spin kernel \(\pm qC\),
\begin{equation}
 \E_\pm F_B=\pm\frac{4gq^g}{N}
   \sum_{\gamma\in\cC_g(B)}\ \prod_{e\in\gamma} B_e C_e ,
 \label{eq:mean}
\end{equation}
where \(\cC_g(B)\) consists of the unoriented \(g\)-cycles in the support of \(B\).
\end{lemma}
\begin{proof}
Each term in the trace is a signed closed walk. An odd closed walk of length \(g\) cannot repeat a vertex other than its endpoints: splitting there would give a shorter odd closed walk, which would contain an odd cycle. Each contributing walk thus traverses an entire \(g\)-cycle, multiplying the spin of each vertex exactly once. Grouping orientations and starts gives \(2g\chi_{V(\gamma)}\prod_{e\in\gamma} B_e\). The support of \(C\) restricted to those vertices has no chord by the same odd-girth argument. A contributing permutation in its principal determinant either uses a cycle of length at least three or pairs vertices into transpositions. The latter alone cannot cover odd order. The only possibilities are the two orientations of the full cycle, each having positive permutation sign because \(g\) is odd. Thus \(\det C_{V(\gamma)}=2\prod C_e\). The spin moment formula now proves \eqref{eq:mean}.
\end{proof}
In particular \(B=C\) gives a weighted sum of squares of cycle products. With \(B=Q\), \(C=\widetilde C\), each product \(Q_e\widetilde C_e=a/g\) on a folded-slice edge. Each of the \(2^k\) slices has \(M_g\) cycles. Thus the statistic used in Theorem~\ref{th:main} is
\begin{equation}
 G(s)=F_Q(s)=2^{-k}\sum_y p_y\,\frac1n\Tr[(D_{s_y}C_g)^g],
 \qquad \E_\pm G=\pm\frac{2g!}{g^g}(qa)^g.\label{eq:G}
\end{equation}
The factor \(p_y\) arises because \(g\) is odd. Without it, slice means cancel, since \(\sum_y p_y=0\). The \(g\)-th trace with \(B=\widetilde C\) is \(a^g G\): every participating walk stays within one slice. Its sign is just as useful, but the generic sensitivity estimate below, applied without extracting \(a^g\), would lose an exponential factor.

\begin{lemma}[Sensitivity and tail bound]\label{lem:conc}
For any real contraction \(B\), \(|F_B|\le1\) and one coordinate change alters \(F_B\) by at most \(2g/N\). For any finite determinantal law with Hermitian correlation \(K\) and Hamming-\(L\)-Lipschitz real \(f\),
\begin{equation}
 \Prob(\pm(f-\E f)\ge t)\le e^{-t^2/(8NL^2)}\qquad(t>0),\label{eq:tail}
\end{equation}
where each sign denotes a separate one-sided bound. For a rank-\(N/2\) projection, \(8N\) can be replaced by \(4N\).
\end{lemma}
\begin{proof}
Write \(U=D_sB\), \(V=D_{s'}B\). Both are contractions, so \(|\Tr U^g|\le N\). For neighboring bitstrings \(U-V\) has rank at most one and trace norm at most 2. Telescoping
\(U^g-V^g=\sum_{i=0}^{g-1}U^i(U-V)V^{g-1-i}\)
and bounding the trace of each term by 2 yields the Lipschitz assertion on the entire cube, not just the particle-number support.

Pemantle and Peres \cite[Proposition~2.2 and Theorem~3.1]{pemantle} give the one-sided exponent \(-t^2/(8bL^2)\) for a homogeneous strong Rayleigh law of size \(b\), in particular for a rank-\(b\) projection DPP. For a mixed correlation let \(S=\sqrt{K(I-K)}\) and form
\[
 \Pi=\begin{pmatrix}K&S\\ S&I-K\end{pmatrix}.
\]
As \(S\) commutes with \(K\), direct multiplication gives \(\Pi^2=\Pi\), and \(\Tr\Pi=N\). By equality of inclusion probabilities the restriction of its DPP to the first \(N\) coordinates has kernel \(K\). Extend \(f\) by ignoring the other coordinates and apply the homogeneous inequality to \(f\) and \(-f\). For a pure rank-\(N/2\) law apply it directly without dilation.
\end{proof}

\begin{proof}[Proof of the global part of Theorem~\ref{th:main}]
Decide according to the sign of \(G\) (ties arbitrary). An incorrect decision requires a deviation of at least \(\mu\) in the unfavorable direction. Equations~\eqref{eq:G} and~\eqref{eq:tail} with \(L=2g/N\) prove \eqref{eq:err}. If each sector error is at most \(u\), the two probabilities of deciding plus differ by at least \(1-2u\). TV therefore has this same lower bound. Stirling's formula and \(N=2^{cg-1}\) give
\begin{equation}
 \frac{N\mu^2}{32g^2}
  =\frac{\pi}{8g}\left(\frac{2^cq^2a^2}{e^2}\right)^g(1+O(1/g)).
 \label{eq:stirl}
\end{equation}
The dilation in the concentration proof is not part of the measurement. For \(R>1\) the error is \(\exp[-\Omega(N^{\log R/(c\log 2)}/\log N)]\).

One need not enumerate cycles or approximate tiny real eigenvalues. Up to a common positive denominator, \(G\) is the integer
\(\sum_y p_y\Tr[(D_{s_y}W_g)^g]\).
Direct multiplication costs \(O(g2^k n^3)=N^{1+2/c+o(1)}\) arithmetic operations. Intermediate powers count signed walks with at most \(g\) choices per step, hence require \(O(\log N+g\log g)\) bits including the final sum. This proves polynomial bit complexity.
\end{proof}

\paragraph{Sufficient parameters.}
For \(a^2=1/c\) the condition in the theorem is \(q>e\sqrt c\,2^{-c/2}\). Because \(2^c/c\to\infty\), any fixed \(\eta<1/2\), \(\eta\ge0\), is possible with an appropriately chosen \(c\). At \(c=6,\ q=0.9\) the growth factor in \eqref{eq:stirl} is \(1.16930\), giving an equal-edge example at 5\% bit error. At \(c=8,\ q=0.5\) it is \(1.08268\), giving an equal-edge example at 25\% error. With \(c=4,\ a^2=3/4,\ q=0.9\) the ratio of slice to auxiliary edge magnitudes is three and the growth factor is \(1.31546\). At \(g=21\) the last parameters give a bound of about \(0.00256\) in \eqref{eq:err}, but require \(2^{83}\) modes. These are sufficient decoder guarantees, not noise thresholds or achievable laboratory sizes.

Figure~\ref{fig:noise} isolates the equal-edge guarantee. Increasing \(c\) extends the proven noise range at the cost of more modes: at fixed \(g\), increasing \(c\) by one multiplies \(N\) by \(2^g\).

\begin{figure}[htbp]
\centering\includegraphics[width=0.95\linewidth]{figs/noise.pdf}
\caption{For \(a^2=1/c\), each vertical segment is the range of nonnegative bit-error rates satisfying \(R>1\). The open endpoint is \((1-e\sqrt{c}\,2^{-c/2})/2\) and is excluded. The short horizontal ticks mark the two equal-edge examples in the text, not measurements. No equal-edge guarantee follows from this criterion for integers \(2\le c\le5\). Outside the segments the criterion does not decide success or failure.}\label{fig:noise}
\end{figure}

\section{What a set of coordinates can detect}\label{sec:local}

Both the noisy success probability and the coordinate obstruction are needed for a separation. To bound the latter set
\(\Lambda^2=\max\{a^2,(1-a^2)/(c-1)\}\), so all entries of \(\widetilde C\) have magnitude at most \(\Lambda/\sqrt g\). The proof below applies more generally to any real symmetric zero-diagonal contraction supported on a subgraph of this cube plus matching, with this entry bound and no odd cycles shorter than \(g\).

\begin{lemma}\label{lem:minor}
For \(|A|=j\ge1\),
\[
 |\det \widetilde C_A|^2\le
       \left[\frac{\Lambda^2(1+\log_2 j)}{g}\right]^j.
\]
For odd \(j<g\) the determinant vanishes.
\end{lemma}
\begin{proof}
A subset of \(j\) cube vertices spans at most \(j\log_2j/2\) edges. To see this by induction on the cube dimension, split across the last coordinate into parts of sizes \(u\le v\). At most \(u\) edges cross. The induction bound is therefore \((u\log_2u+v\log_2v)/2+u\) (take \(0\log 0=0\)). It is at most \((u+v)\log_2(u+v)/2\) because binary entropy is concave and lies above \(2t\) on \(0\le t\le1/2\). The extra matching contributes at most \(j/2\) edges. The squared norm of a row restricted to \(A\) is at most \((\Lambda^2/g)\deg_A(i)\). Apply Hadamard's inequality, then the geometric-to-arithmetic mean bound to these row norms squared. When \(j<g\), the induced support is bipartite. Changing signs on one color class conjugates the matrix to its negative. An odd determinant equal to its negative vanishes.
\end{proof}

\begin{prop}[Finite coordinate budgets]\label{prop:local}
Fix \(0\le q\le1\) and an integer \(0\le r\le N\). Let \(U\) be any preselected \(r\)-set and let the adaptive reader be any tree of depth at most \(r\), with its random seed independent of the sector and the snapshot. If \(r<g\), the marginal and transcript TVs both vanish. For \(r\ge g\) put
\[
 z_2=\frac{erq^2\Lambda^2(1+\log_2 r)}{g^2},\qquad
 z_1=\frac{erq\Lambda\sqrt{1+\log_2 r}}{g^{3/2}}.
\]
If \(z_2<1\), the marginal TV on \(U\) is at most \((z_2^g/(1-z_2))^{1/2}\). If \(z_1<1\), the TV of the tree transcripts is at most \(z_1^g/(1-z_1)\).
\end{prop}
\begin{proof}
In the Fourier expansion \eqref{eq:law} on \(U\), the two signs differ only on odd sets. Half the sum of absolute probability differences equals the uniform expectation of the absolute value of
\[
 H_U(s)=\sum_{\substack{A\subseteq U\\|A|\ \mathrm{odd}}}
       q^{|A|}\det \widetilde C_A\,\chi_A(s).
\]
If \(u\) is the uniform spin law on \(U\), then \((\E_u|H_U|)^2\le\E_u H_U^2\). Orthogonality makes the latter equal to
\(\sum_{A:\,|A|\ {\rm odd}} q^{2|A|}|\det \widetilde C_A|^2\). Applying Lemma~\ref{lem:minor} and \(\binom rj\le(er/j)^j\) for \(j\ge g\) bounds this sum by \(\sum_{j=g}^r z_2^j\). This proves the first estimate.

A deterministic tree need never query a coordinate twice. Pad a stopped branch by querying unused coordinates until its depth is exactly \(r\), keeping the original output as a function of the enlarged transcript. Each leaf is a specified cylinder on its own \(r\)-set \(U\). The absolute probability difference at that leaf is at most
\[
 2^{1-r}\sum_{j=g}^r\binom rj q^j
       \left[\frac{\Lambda^2(1+\log_2 r)}{g}\right]^{j/2}
 \le 2^{1-r}\sum_{j=g}^r z_1^j .
\]
Summing over \(2^r\) leaves and dividing by two cancels the leading factor. Thus no assumption about the independence of queries or of coordinates is involved. Dropping the padded part cannot increase TV. A randomized tree is a mixture of these experiments with a common random seed. The vanishing assertion for \(r<g\) follows from the absence of differing Fourier coefficients on every such cylinder.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:main}]
For \(r=O(g^{2-\varepsilon})\), \(\log z_2\le-\varepsilon\log g+O(\log\log g)\), and the log marginal bound is at most \(-(\varepsilon/2)g\log g+O(g\log\log g)\). For adaptive depth \(r=O(g^{3/2-\varepsilon})\), the corresponding log bound is at most \(-\varepsilon g\log g+O(g\log\log g)\). Since \(\log N=\Theta(g)\), each beats any inverse power of \(N\). For \(T\) independent preparations, condition on identical past transcripts in a coupling and use the uniform single-preparation bound for the next experiment. The chance of any disagreement is at most \(T\) times that bound. A bounded query supported on a fixed set, with values in \([-1,1]\), has expectation gap at most twice its marginal TV. An oracle returning expectations to inverse-polynomial additive tolerance can therefore give the same answer in both sectors to every such query. These conclusions do not apply to arbitrary joint processing of empirical moments estimated from shared complete snapshots.
\end{proof}

\paragraph{Aligned perturbations.}
Let \(C'\) be a real symmetric zero-diagonal contraction supported on a subgraph of the lift. Suppose all folded-slice edges remain, with the signs of \(Q\) and magnitudes at least \(b/\sqrt g\), and all entries are at most \(L/\sqrt g\) in magnitude. In \eqref{eq:mean} each shortest-cycle product \(Q_e C'_e\) has a lower bound \(b/g\) per edge. Equation~\eqref{eq:count} therefore gives \(\E_+G\ge 2g!(qb)^g/g^g\), with the opposite bound in the minus sector. Lemma~\ref{lem:conc} and Proposition~\ref{prop:local} apply, with \(\Lambda\) replaced by \(L\). Fixed \(b,L>0\) and \(2^c q^2 b^2>e^2\) suffice for the same separation. For instance, normalize \(\widetilde C+E\) by \(1+\delta\), with \(E\) symmetric, zero-diagonal, support-preserving and \(\|E\|\le\delta\). If each slice edge has relative perturbation at most \(\rho<1\), one can take \(b=a(1-\rho)/(1+\delta)\), provided the uniform upper edge bound is retained. This stability assertion concerns discrimination and coordinate access. It guarantees neither purity nor connectivity if all inter-slice edges are removed. New dense edges, unknown rotations and arbitrary sign errors lie outside this statement.

\section{The folded cube without amplification}\label{sec:base}

Now take just the base matrix \(C_g\) on \(n=2^{g-1}\) modes. Write \(V_g(q)\) for the full occupation TV between \((I\pm q C_g)/2\). On a shortest cycle \(A\) let \(\sg_A\) be the product of the edge signs. Lemma~\ref{lem:mean} gives
\[
 \det (C_g)_A=2\sg_A g^{-g/2},\qquad
 \TV(P^+_A,P^-_A)=2(q/\sqrt g)^g .
\]
Indeed, only the full character \(\chi_A\) can differ on those \(g\) vertices. In contrast the difference of the two all-occupied probabilities is \(4\sg_A(q/(2\sqrt g))^g\). All smaller marginals agree and Proposition~\ref{prop:local} applies with \(\Lambda=1\). Thus typical coordinate restrictions need not be assumed; the bound is uniform.

\begin{prop}[Many-shot signal and a high-noise obstruction]\label{prop:base}
For \(0<q\le1\) and \(0<\delta<1\) put \(\nu=2g!q^g/g^g\). Then \(V_g(q)\ge\nu\). With independent preparations, a polynomial-time decoder has sector error at most \(\delta\) whenever
\begin{equation}
 T\ \ge\ \frac{32g^2}{n\nu^2}\log(1/\delta).
 \label{eq:shots}
\end{equation}
The constant 32 can be replaced by 16 at purity. On the other hand, for \(0\le q<1\),
\begin{equation}
 V_g(q)\le \tanh\!\left(\frac{(2q)^g}{2g(1-q^2)}\right).
 \label{eq:upper}
\end{equation}
In particular \(V_g(q)\to0\) at every fixed \(q\le1/2\).
\end{prop}
\begin{proof}
With \(B=C_g\), the trace is
\[
 F(s)=\frac{2g}{ng^{g/2}}\sum_{\gamma\in\cC_g(C_g)}
               \sg_\gamma\chi_{V(\gamma)}(s).
\]
Counting cycles as in \eqref{eq:count} gives sector means \(\pm\nu\). Since \(|F|\le1\), its expectation gap gives the TV lower bound. Hoeffding's inequality on independent shots alone gives the sufficient count \(2\nu^{-2}\log(1/\delta)\). To obtain \eqref{eq:shots}, realize the \(T\) independent samples as one DPP with \(T\) block-diagonal kernels. The average of the \(T\) traces has sensitivity at most \(2g/(Tn)\). Lemma~\ref{lem:conc} on \(Tn\) coordinates gives the result. By Stirling's formula the sufficient count, apart from \(\log(1/\delta)\), is \(n^{2\log_2(e/q)-1+o(1)}\), one power of \(n\) below the elementary shot-wise exponent. Before rounding the shot counts, the ratio of their sufficient bounds is \(n/(16g^2)\) with the mixed-state constant.

For \(q<1\), the probabilities in both sectors are positive and the log-determinant power series converges absolutely since \(\|qD_s C_g\|<1\). Even powers cancel in the log likelihood ratio, and odd traces below degree \(g\) vanish by odd girth. All traces have magnitude at most \(n\). Thus
\[
 \left|\log\frac{p_+(s)}{p_-(s)}\right|
 \le 2n\sum_{\substack{\ell\ge g\\\ell\ {\rm odd}}}\frac{q^\ell}{\ell}
 \le\frac{(2q)^g}{g(1-q^2)}.
\]
If the absolute log ratio is at most \(u\), the pointwise ratio
\(|p_+-p_-|/(p_++p_-)\) is at most \(\tanh(u/2)\). Its expectation under the balanced mixture is TV, proving \eqref{eq:upper}.
\end{proof}

Equation~\eqref{eq:shots} does not yield a one-shot theorem in the base family. Nor does a diverging sum of squared shortest-cycle moments explain a large one-shot signal. In fact at purity their sum is \(4M_g/g^g=2n(g-1)!/g^g\), asymptotic to \(\sqrt{2\pi/g}(2/e)^g\). What overlapping cycles \emph{do} guarantee is an inverse-polynomial aggregate signal where disjoint rings of the same edge strength cannot. Each disjoint \(g\)-ring with the same covariance edge magnitude \(q/(2\sqrt g)\) and opposite flux signs has TV \(2(q/\sqrt g)^g\). At most \(n/g\) can fit. The TV of the product is bounded by the sum of the block TVs, which here is \(n^{-\omega(1)}\). The base graph instead has \(V_g(q)\ge\nu=n^{-O(1)}\) for fixed \(q>0\).

This comparison is with disjoint \emph{rings}, not with disjoint folded cubes. Polynomially many independent folded-cube copies also permit reliable one-shot discrimination on the enlarged system, by \eqref{eq:shots} applied across copies. The lift both keeps the support connected and preserves comparable within- and between-slice couplings. It uses \(N=2^{c-1}n^c\) modes, not \(n\). Concentration, rather than an independent-copy argument, justifies the lift. A complementary base variant uses a signed folded adjacency \(W\) with \(\|W\|\le B\sqrt g\) for fixed \(B\ge1\), scaling to \(C=W/(B\sqrt g)\). The local bounds use edge constant \(1/B\), and \eqref{eq:mean} with test \(C\) gives mean magnitude \(2g!q^g/(B^2 g)^g\). Thus purity is unnecessary for a polynomial-shot signal. With comparably bounded edge weights the same argument uses upper and lower edge bounds separately.

\section{Limits of an isolated hidden loop}\label{sec:ring}

The ring obstruction above has a sharp form independent of the zero pattern of the correlation matrix. The scalar spectral-width step reflects the classical sharp next-moment range on \([0,1]\) studied by Skibinsky \cite{skibinsky}; the rescaled Chebyshev spectral grids already appear in Diakonikolas, Kane and Stewart \cite[Appendix~A, Proposition~14 of the arXiv version]{dks}. Here the point is the corresponding bound and its attainment for full determinantal occupation laws. It is a statement about exact equality of \emph{every} proper marginal. Approximate equality or equality only through the first few orders is not the hypothesis.

\begin{prop}[Extremal proper-marginal bound]\label{prop:cap}
If \(K,L\) are \(b\times b\) Hermitian positive contractions whose proper principal minors agree, then
\[
  \TV(P_K,P_L)=2^{b-1}|\det K-\det L|\le 2^{1-b}.
\]
The bound is attained for every \(b\ge1\).
\end{prop}
\begin{proof}
Inclusion--exclusion for the exact occupied set \(S\) leaves only the full determinant difference, with sign \((-1)^{b-|S|}\). For its magnitude, the two monic characteristic polynomials have the same nonconstant coefficients, since these are sums of proper minors. Their roots lie in \([0,1]\). Write the polynomials as \(H(t)\pm d\) with \(d=|\det K-\det L|/2\); the case \(d=0\) is immediate. Let \(x_1\le\cdots\le x_{b-1}\) be the critical points of \(H\), counted with multiplicity, and add \(x_0=0,\ x_b=1\). By Rolle interlacing, the same points interlace the ordered roots of both \(H+d\) and \(H-d\). Thus on \(x_i\) the signs of both monic polynomials are weakly \((-1)^{b-i}\), including at the endpoints. It follows that \((-1)^{b-i}H(x_i)\ge d\) for all \(i\). This also forces the \(x_i\) to be distinct. These arguments apply to repeated roots by the weak form of interlacing.

The monic polynomial \(U(t)=2^{1-2b}T_b(2t-1)\), where \(T_b\) is the Chebyshev polynomial, has uniform norm \(2^{1-2b}\) on the interval. If \(d\) exceeded that value, \(H-U\) would alternate strictly on \(b+1\) points despite having degree at most \(b-1\). Thus \(2d\le2^{2-2b}\).

For \(b\ge3\) take covariance \(I/2+A_\phi/4\), where \(A_\phi\) is the Hermitian adjacency of a cycle with total phase \(\phi=0\) or \(\pi\). Every proper induced graph is a forest, so diagonal phase changes remove its edge phases. The twisted Fourier modes have adjacency eigenvalues \(2\cos((2\pi j+\phi)/b)\), \(0\le j<b\). Therefore the covariance is a positive contraction with characteristic polynomial \(2^{1-2b}[T_b(2t-1)-\cos\phi]\) (the identity for simple roots extends by continuity). The two choices give the required gap. For \(b=2\) use \(I/2\) and the matrix with all entries \(1/2\). For \(b=1\) take the two deterministic occupations.
\end{proof}

\begin{cor}[Spectators outside one loop]\label{cor:spectator}
Suppose two Hermitian positive contractions differ only in the phase of one edge and its conjugate. Suppose this edge belongs to exactly one simple cycle \(\gamma\) in their common support. If the cycle has length \(b\ge3\), covariance edge magnitudes \(w_e\), and total phases \(\theta,\theta'\), then the full TV is
\[
 2^b|\cos\theta-\cos\theta'|\prod_{e\in\gamma}w_e\ \le\ 2^{1-b}.
\]
\end{cor}
\begin{proof}
For occupied set \(S\), the exact probability is \((-1)^{|S^c|}\det(K-I_{S^c})\), where \(I_{S^c}\) has ones only on the indicated diagonal. A transposition on the changed edge is phase independent. Every phase-dependent permutation must use an oriented copy of \(\gamma\); the reversed orientation supplies the conjugate. The remaining determinant is precisely that on the complement of \(V(\gamma)\), with the same empty-site diagonal shift there. Its absolute value is the marginal probability of the specified exterior pattern. Hence the absolute full probability difference is
\(2|\cos\theta-\cos\theta'|\prod w_e\) times that exterior probability, independent of the pattern on \(\gamma\). Sum over the \(2^b\) interior patterns and the exterior law, and divide by two. The same number is the TV of the cycle restriction, whose proper minors agree since deleting any cycle vertex removes every phase-dependent term. Proposition~\ref{prop:cap} gives the cap.
\end{proof}

The hypothesis on the changed edge matters. On the folded cube a large number of shortest cycles share vertices and edges. One cannot distribute a budget \(2^{1-g}\) over \(n/g\) isolated loops simply because \(g\) is the first order of disagreement. At \(g=5\) that prescription gives \(0.2\), which is below the exact TV in the next section.

Number conservation matters too. For an antisymmetric pairing matrix \(A\) with \(A_{ij}=1\) for \(i<j\), all even principal Pfaffians equal 1. Expanding the Pfaffian along the first row reduces it to the alternating sum of an odd number of ones, starting with \(+1\). In the normalized paired Gaussian state with amplitudes proportional to these Pfaffians, occupation strings are uniform on even parity. Applying the first Majorana flips the first occupation and produces a Gaussian state uniform on odd parity. The full TV is one and all proper marginals agree. These are separate parity sectors, not a coherent superposition of parity sectors. This control lies outside the determinantal occupation class of Proposition~\ref{prop:cap}.

\section{Finite certificates and measured distances}\label{sec:cert}

\paragraph{An exact sixteen-mode distance.}
For the pure base pair with \(g=5\), only the \(\binom{16}{8}=12870\) half-filled sets contribute. For each such \(S\), let \(e_j=[t^j]\det(I+t(W_5)_S)\). The shortest odd cycle has length five, so \(e_1=e_3=0\). Evaluating at \(t=\pm1/\sqrt5\) gives
\[
 \det((K_+)_S)-\det((K_-)_S)=\frac{z_S}{16000\sqrt5},
 \qquad z_S=5e_5+e_7 .
\]
An integer enumeration is specified by the following recurrence, initialized with \(e_0=1\). In each eight-subset form \(A=(W_5)_S\), set \(t_i=\Tr(A^i)\), and compute, successively for \(j=1,\ldots,7\),
\[
 e_j=\frac1j\sum_{i=1}^j(-1)^{i-1}e_{j-i}t_i .
\]
For each set, accumulate one count at \(z_S=5e_5+e_7\). The resulting integer histogram is
\[
\begin{array}{c|rrrrr}
z_S & -10 & -2 & 0 & 2 & 10 \\ \hline
\text{frequency} & 480 & 2400 & 7110 & 2400 & 480
\end{array}
\]
Its weighted absolute sum is \(19200\), so \(V_5(1)=19200/(32000\sqrt5)=3\sqrt5/25\). This exceeds \((16/5)2^{-4}\), while the single-pentagon TV is only \(2/5^{5/2}\).

\paragraph{A coupled second moment.}
A variance computation provides a finite cross-check where independence of slices would be unwarranted. Take \(g=5,\ k=1\) and equal edge magnitudes, i.e., \(a^2=5/6\). Let \(V=\sqrt6\,\widetilde C\) be the integer signed adjacency on 32 modes. Express \(G\) from \eqref{eq:G} as \(10/(32\cdot5^{5/2})\) times a sum of 384 characters \(\chi_A\) with coefficients \(w_A=p_y\sg_A\). For each ordered pair accumulate \(w_Aw_B\) at \(D=A\dif B\), obtaining coefficients \(c_D\) on 59,577 distinct sets, all with \(c_D\ne0\). Define \(S_j=\sum_{|D|=j} c_D \det V_D\) with empty determinant 1. Exact integer determinants give
\[
\begin{array}{c|rrrrrr}
j & 0 & 2 & 4 & 6 & 8 & 10\\ \hline
S_j&384&0&1920&-5760&3840&973056
\end{array}
\]
This can be reproduced by listing the vertex masks of the 192 cycles from all starting vertices and the \(5!\) generator orders, deduplicating by vertex set within each slice. Form ordered pairs using XOR of their masks and evaluate their even principal determinants by fraction-free elimination, swapping a nonzero pivot into position when necessary. The spin identity gives exactly
\begin{equation}
 \E_\pm G^2=\frac{100}{32^2\cdot5^5}
     \sum_{j=0,2,\ldots,10} S_j (q/\sqrt6)^j .
\end{equation}
At purity the second moment is \(1091/64800\) and the variance is \(4687/324000\). Negative intermediate coefficients are cancellations among determinants, not negative probabilities.

\paragraph{Numerical checks.}
For small base instances all spin probabilities can be obtained directly from \eqref{eq:law}. At \(g=5\) full enumeration of \(2^{16}\) spin patterns gives full TVs \(0.2683281573\), \(0.1524241800\), and \(0.0071274667\) at \(q=1,0.9,0.5\), respectively, with trace means \(0.0768\), \(0.045349632\), and \(0.0024\) in the plus sector. These are floating-point checks except for the pure distance certificate above. The maximum one-bit change of the trace is \(0.357771\), below the bound \(10/16\). At \(q=0.98,0.9,0.5\), direct noisy probabilities agree with the Walsh convolution of the pure law and independent bit flips to within \(1.31\times10^{-18}\) per pattern.

For larger examples, choose a sector uniformly and draw \(s\) by sequential conditioning of its DPP. With both joint likelihoods evaluated on the same draw, the bounded response
\[
 Z(s)=\frac{|p_+(s)-p_-(s)|}{p_+(s)+p_-(s)}
\]
has balanced-mixture expectation \(\TV(P_+,P_-)\). Absent support in one sector gives \(Z=1\). With \(M\) independent draws, an individual 95\% Hoeffding interval has half-width \(\sqrt{\log(40)/(2M)}\) before truncation to \([0,1]\). This is sampling uncertainty conditional on a correct sampler and likelihood evaluator, not a rounding-error certificate. In a sequential check the occupied and empty branches use probabilities \(p\) and \(1-p\), with \(p\) the current leading diagonal of the conditional kernel. If \(v\) is that coordinate's remaining column, the remaining kernel changes by \(-vv^*/p\) or \(+vv^*/(1-p)\), respectively, on a branch of positive probability. Full joint determinants can therefore check source likelihoods computed independently by accumulating branch probabilities.

\begin{table}[htbp]\centering\small
\caption{Balanced-mixture estimates of full occupation TV. A base row has no auxiliary directions. The finite lifted examples use equal edge magnitudes. Intervals refer to the TV estimate, not the success rate of the matched trace.}\label{tab:numerics}
\begin{tabular}{@{}llrrrr@{}}\toprule
Family & \((g,k)\) & \(q\)&Draws & TV estimate & 95\% interval\\ \midrule
Base & \((9,0)\)&1&8192&0.75919&[0.74418, 0.77419]\\
     & \((9,0)\)&0.98&2048&0.48417&[0.45416, 0.51418]\\
     & \((9,0)\)&0.90&2048&0.12671&[0.09670, 0.15672]\\
     & \((9,0)\)&0.75&2048&0.01765&[0, 0.04766]\\
     & \((9,0)\)&0.50&2048&0.00038&[0, 0.03039]\\
     & \((13,0)\)&1&128&0.96418&[0.84414, 1]\\
     & \((13,0)\)&0.98&64&0.41980&[0.25004, 0.58957]\\
     & \((13,0)\)&0.90&64&0.06662&[0, 0.23638]\\ \midrule
Lift & \((5,1)\)&1&4096&0.42228&[0.40106, 0.44350]\\
     & \((5,1)\)&0.90&4096&0.21641&[0.19519, 0.23763]\\
     & \((5,3)\)&1&2048&0.73446&[0.70445, 0.76447]\\
     & \((5,3)\)&0.90&2048&0.28611&[0.25610, 0.31612]\\ \bottomrule
\end{tabular}
\end{table}

The eight base rows were recomputed from 16,640 likelihood pairs saved by the original base simulations. These reductions did not regenerate the large samples or all their likelihoods. For the pure base pair, exact integer determinants on eight sampled configurations at \(g=9\) and floating-point Cholesky factorizations on eight at \(g=13\) checked selected likelihoods, not all of them. No large-base TV in the table is an exact distance.

Across the four lifted runs in Table~\ref{tab:numerics} and Figure~\ref{fig:decoders}, the largest absolute discrepancy between the accumulated and direct source log likelihoods was \(4.41\times10^{-13}\). A separate integer check reconstructed the signed cycle sum from each of the 12,288 saved occupancy strings. Its sign agreed with the computed trace on every draw, including all 6,482 exact ties. The matched trace achieved observed accuracies of \(0.615,0.577,0.642,0.599\), respectively, assigning half credit at ties. These need not equal the balanced optimal success \((1+\TV)/2\). Sparse integer checks of the signing and its square, degrees and odd girths included \((g,k)=(13,1)\) with 8192 modes. Direct tests of the slice trace decomposition at \(g=5,\ k=1,2,3\) differed by at most \(6.94\times10^{-17}\). These computations are \emph{not} simulations at the asymptotic parameter ratios in Theorem~\ref{th:main}.

Auxiliary exhaustive and sampled checks complement the four lifted simulations. At \(g=5,k=3,a^2=3/4\), direct cycle-minor evaluation agreed with the weighted mean \eqref{eq:G} to \(3.54\times10^{-16}\). After a sampled support-preserving relative perturbation and normalization to a contraction, the direct plus mean at \(q=0.9\) was \(0.0202423\), above the edge-based lower bound \(0.0184031\). A separate six-mode contraction with triangular support checked the matched-cycle mean to \(1.31\times10^{-18}\). Restricting an eight-mode projector to its first four coordinates reproduced a mixed four-mode law to \(2.23\times10^{-16}\) per pattern. Thirty-two random depth-six trees on the sixteen-mode base example had transcript TVs between \(0.0011180\) and \(0.0201246\). The count \(\binom65\cdot2/5^{5/2}=0.21466\ldots\) is a valid uniform bound there because only degree-five moments can differ. A random collection of trees is not an optimization over all trees.

\begin{figure}[htbp]
\centering\includegraphics[width=0.96\linewidth]{figs/decoders.pdf}
\caption{One snapshot, two decision rules. In each finite \(g=5\) equal-edge lift the circle gives the fraction of correct signs of \(G\), with half credit at ties. The diamond estimates the optimal balanced success as \((1+\widehat{\TV})/2\) from likelihoods on the same draws. The vertical separation is descriptive, not a confidence interval. The dotted line is chance. These four parameter settings at two sizes are not tests of the asymptotic noise guarantee.}\label{fig:decoders}
\end{figure}

\paragraph{Contrasts with single-loop constructions.}
Separate finite-control computations used the original loop and pairing models. At a cycle of length five with covariance edge magnitude \(0.18\), a flux change from 0 to \(\pi\) has TV \(2^6(0.18)^5=0.0120932352\), unchanged when a tail of one through six vertices is attached. In a ten-cycle extremizer, conditioning on a rare assignment on eight coordinates raised a conditional TV to \(0.05556\), whereas the unconditional TV was \(0.001953125\). Weighting conditional TVs by the common marginal masses returned the unconditional value. Thus access to a selected, unpriced rare conditional would be a different measurement model.

For comparison, networks of \(2,3,4\) equal paths of length three between two vertices, with alternating path fluxes versus common flux and the adjacency scaled to a contraction in both sectors, gave TVs \(0.03125,\ 0.01594,\ 0.00940\). Nor does flatness alone force a large signal. Taking the projector \(\frac12\left(\begin{smallmatrix}I&U\\U^*&I\end{smallmatrix}\right)\) with two alternating layers of balanced nearest-neighbor rotations on an even ring and changing one seam phase by \(\pi\) gave TVs \(0.125,\ 0.03125,\ 0.0078125,\ 0.001953125\) for ring sizes \(4,6,8,10\). These are finite controls, not universal bounds for overlapping paths or circuits.

\section{What remains open}

The simulations suggest asking whether \(V_g(1)\to1\) for the unlifted folded cube. Even a positive limiting lower bound independent of \(g\) is not obtained here. The concentration exponent for \(c=a=q=1\), interpreted in the base formula, has growth factor \(2/e^2<1\). The log-likelihood obstruction \eqref{eq:upper} is not valid at the singular endpoint \(q=1\). Neither fact decides the question; the one-snapshot limit for fixed \(1/2<q<1\) is also unresolved. In particular, the modified connected family must not be read as its solution.

The noise criterion and adaptive coordinate exponent are sufficient bounds. We do not establish optimality of either. The construction is not a bounded-degree Euclidean lattice, and the extra modes carry a real preparation and readout cost. An experiment allowed to rotate the basis can directly probe correlation entries that change sign. The distinction proved here is between two ways of reading \emph{fixed-basis} occupations of known, classically simulable states, not a quantum computational advantage.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. GPT-6 Astra Max assisted with the original research and its extension, including mathematical derivations, literature analysis, critique, and computations. GPT-6.2 Astra Ultra assisted with manuscript preparation, mathematical editing, literature checks, computational replay, figures, and final integration. Gemini 4 Neon High provided an independent manuscript review. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}